\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum number of points forcing a monotone Euclidean contraction beyond dimension d+2},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\rank}{\operatorname{rank}}
\title{The minimum number of points forcing a monotone Euclidean contraction beyond dimension \(d+2\)}
\author{Peiwei Wu\qquad Qian Peng\thanks{Corresponding author.}}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many labeled points in \(\mathbb R^d\) can force a continuous contraction to use more than two extra dimensions?
For every \(d\ge6\), the answer is \(d+4\). Every contraction of at most \(d+3\) points admits a motion in \(\mathbb R^{d+2}\) with the prescribed endpoints and all pairwise distances nonincreasing. We construct \(d+4\) points for which every such motion passes through a configuration of affine dimension \(d+3\). Only five disjoint pairs change distance. When their squared distances have completed half their total decrease, the points are affinely independent, regardless of the order of the changes.
\end{abstract}

\section{The point threshold}
Consider ten labeled points that start and finish in six-dimensional space.
Suppose that every pair is at least as close at the finish as at the start.
Can the points move between the two configurations in eight dimensions if
no pair is ever allowed to move farther apart? We give endpoints for
which a ninth dimension is necessary. Removing one label changes the
answer for every choice of endpoints: nine points always fit in eight
dimensions throughout the motion. The same one-point threshold occurs in
every dimension \(d\ge6\).

For labeled configurations \(p=(p_i)_{i=1}^N\) and \(q=(q_i)_{i=1}^N\)
in \(\R^d\), call \(q\) a \emph{contraction} of \(p\) if
\(\|q_i-q_j\|\le\|p_i-p_j\|\) for every pair \(i,j\).
A \emph{monotone realization} in \(\R^m\) is a continuous path of
labeled points whose pairwise distances are nonincreasing and whose
initial and final distance lists agree with those of \(p\) and \(q\),
respectively. For \emph{prescribed endpoints} we require the actual
initial and final points to be the standard inclusions of \(p\) and
\(q\) into the ambient space.
Let \(M(d)\) denote the least \(N\) for which some contraction of \(N\)
points in \(\R^d\) has no monotone realization in \(\R^{d+2}\).

\begin{theorem}\label{th:min}
For every \(d\ge6\), \(M(d)=d+4\). The same minimum holds for prescribed
endpoints. For each such \(d\), there are endpoints with \(d+4\) labels
for which every monotone realization, in any Euclidean space, contains
an intermediate configuration of \(d+4\) affinely independent points.
\end{theorem}

Two extra dimensions have a geometric significance. Bezdek and Connelly
used continuous motions in \(\R^{d+2}\) to compare volumes of unions
and intersections of balls. This yields the Kneser--Poulsen inequalities
for at most \(d+3\) balls~\cite[Theorem~1 and Corollary~4]{bezdek}.
Theorem~\ref{th:min} gives the first point count for which a motion in
that ambient dimension can fail. It makes no volume assertion.

A different threshold arises when the target is \(2d\), the dimension
in which any contraction in \(\R^d\) has a monotone realization.
Belk and Connelly~\cite{belk} and Cheng, Tan and Zheng~\cite{cheng}
constructed examples on \((d+1)^2\) points that require all \(2d\)
dimensions. They asked how few points can force that dimension.
In dimension six their target is twelve and ours is nine. In dimension
three the two targets coincide, and eight points are necessary and
sufficient~\cite{eight}.

\section{Two endpoint configurations}
The endpoint data must control every possible motion between its endpoints.
We arrange that only five distances can change and use them to reconstruct
the affine dimension at each time. On the space of zero-sum coefficients, the distances determine a single quadratic form.

For \(N\ge2\) put \(H=\{c\in\R^N:\sum_i c_i=0\}\). A configuration \(p\)
determines the positive semidefinite form
\[
 G_p(c)=\left\|\sum_i c_i p_i\right\|^2
       =-\frac12\sum_{i,j} c_i c_j\|p_i-p_j\|^2 \qquad(c\in H).
\]
Thus its squared distances determine the form. Conversely, any positive
semidefinite form \(G\) on \(H\) is realized in \(\R^{\rank G}\).
Fix a base label \(N\), use the images of \(e_i-e_N\) in \(H/\ker G\)
as points, and give the quotient the inner product induced by \(G\).
The squared distance between labels \(i,j\) is \(G(e_i-e_j)\).
The affine dimension is \(\rank G\).

Take \(d=6+k\), \(k\ge0\), and \(N=10+k\). Use five pairs labeled
\(i+,i-\), \(1\le i\le5\), and \(k\) singleton labels. Write the coefficients
of \(c\in H\) as \(c_{i+}=x_i+y_i\), \(c_{i-}=x_i-y_i\), and \(v_j\) at
singleton \(j\). Then \(2\sum_i x_i+\sum_j v_j=0\).
Set \(a_i=i\). For \(s=(s_i)_{i=1}^5\in[0,1]^5\) put
\begin{align*}
 G_s(c)={}&\Big(\sum_i a_i x_i\Big)^2+\sum_j v_j^2+\sum_i s_i x_i^2\\
          &+\Big(\sum_i y_i\Big)^2+\Big(\sum_i a_i y_i\Big)^2
            +\sum_i(1-s_i)y_i^2 .
\end{align*}
At \(s=\mathbf0\) the kernel has \(y=v=0\) and
\(\sum_i x_i=\sum_i a_i x_i=0\). At \(s=\mathbf1\) it has \(x=v=0\)
and \(\sum_i y_i=\sum_i a_i y_i=0\). The two moment equations are
independent. Both kernels have dimension three, so both endpoints are
realized in \(\R^{(9+k)-3}=\R^d\). Call the resulting configurations
\(p,q\), respectively. For every \(s\),
\[
  G_s(c)-G_{\mathbf0}(c)
     = \sum_i s_i(x_i^2-y_i^2)=\sum_i s_i c_{i+}c_{i-}.
\]
Evaluation at \(e_u-e_v\) shows that the squared distance in pair \(i\)
decreases by \(s_i\); all other squared distances stay fixed.
In particular \(q\) is a contraction of \(p\).
The two labels within pair \(i\) have final squared distance \(1+a_i^2>0\).
For labels from different pairs, the vector \(e_u-e_v\) has a nonzero
\(x\) coordinate, and \(G_{\mathbf1}\) contains \(\sum_i x_i^2\). A
difference involving a singleton has a nonzero \(v\) coordinate.
Thus all labels are distinct at both endpoints.

\section{The forced intermediate dimension}
Consider any continuous monotone realization between the endpoint
distance lists just constructed. A distance that agrees at the endpoints
stays fixed. Let \(s_i(t)\) record the decrease so far in the squared
distance in pair \(i\). The preceding distance identity and uniqueness
of the form on \(H\) imply that the Gram form at time \(t\) equals
\(G_{s(t)}\).

\begin{lemma}\label{lem:cross}
If \(\sum_i s_i=5/2\), then \(G_s\) is positive definite on \(H\).
\end{lemma}
\begin{proof}
Each \(s_i\) lies in \([0,1]\). Three zeros would give a sum of at most
two, and three ones would give a sum of at least three. Thus at most two
entries are zero and at most two are one.

Suppose \(G_s(c)=0\). The squared terms force \(v=0\) and allow \(x_i\)
to be nonzero only where \(s_i=0\). The zero-sum condition on \(c\)
and the first square in \(G_s\) give
\(\sum_i x_i=\sum_i a_ix_i=0\). On a support of size at most two these
equations force \(x=0\), since the weights on distinct indices are
different. Likewise \(y_i\) can be nonzero only where \(s_i=1\);
the two squares in \(y\) give the same moment equations, so \(y=0\).
Hence \(c=0\).
\end{proof}

For example, \(s=(1,1,\tfrac12,0,0)\) represents two completed changes,
one partial change and two that have not begun. Only \(x_4,x_5\) and
\(y_1,y_2\) could survive the diagonal terms. The two moment equations
force each pair of coefficients to vanish. The lemma covers every order of the five changes by the
same count.

The sum of the five changes goes continuously from zero to five. At a
crossing of \(5/2\), Lemma~\ref{lem:cross} forces affine dimension
\(\dim H=d+3\), proving the obstruction in Theorem~\ref{th:min}.
The crossing is in the open time interval.

\begin{proof}[Completion of the minimum calculation]
For \(N\) labels, anchor one label and let \(P,Q\) be the two
\((N-1)\)-dimensional Gram matrices. The positive semidefinite square
root of \((1-t)P+tQ\) depends continuously on \(t\). Its columns and
the anchored zero realize the affine interpolation of every squared
distance, so all distances are nonincreasing. Thus \(N-1\) coordinates
suffice for \(N\ge2\); the empty and singleton cases are immediate.
When \(N\le d+3\) this gives a realization in \(\R^{d+2}\).
For our \(N=d+4\) example the same interpolation shows that \(d+3\)
dimensions suffice, as well as being necessary.

For fixed endpoint positions, anchor and align the first configuration by
a rigid isometry. A rigid isometry taking the final configuration to the
prescribed \(q\) can be chosen orientation preserving: if a sign change
is needed, compose it with a reflection fixing the affine hull of the
final configuration, which has codimension at least two in \(\R^{d+2}\).
The orientation-preserving Euclidean isometries are path connected.
Appending such a rigid motion preserves all pair distances.
In Lean the alignment is implemented with a continuous family of
orthogonal maps and a continuous translation.
\end{proof}

\section{Formal verification}
The proof sources and rebuild instructions are archived with the original
preprint~\cite{archive}. The declaration \texttt{MotionThreshold.minimum\_points} asserts an
\texttt{IsLeast} statement over all natural point counts and every
\(d\ge6\). Its definition quantifies over actual Euclidean points and
continuous point paths, with all labeled distances required to be
nonincreasing. The companion declaration
\texttt{MotionThreshold.minimum\_points\_fixed} uses the standard
inclusion at both endpoints. The stronger declaration
\texttt{MotionThreshold.sharp\_witnesses} supplies the same-time affine
independence statement in every ambient dimension with the augmented
vectors \((1,p_i(t))\).
The Lean development proves the endpoint realization by factoring the
two sums of squares through spaces with at most \(6+k\) coordinates.
It reconstructs the form along an arbitrary motion from its distances
and proves the small-point bound by the continuous matrix square root.
The axiom reports for the main declarations list propositional
extensionality, classical choice and quotient soundness. The accompanying
source and replay instructions use Lean~4.19.0 and a pinned mathlib commit.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng jointly directed the study of the point threshold
and the development of the manuscript, with particular emphasis on the
distinction between motion dimension and ball-volume comparison.
They used OpenAI Codex to develop the five-pair construction, search the
related literature, implement and test the Lean proofs, and draft and
edit the manuscript.

\end{document}